\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[margin=25mm]{geometry}
\usepackage[colorlinks,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfusetitle]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{Definable sets and multiplication for exponential Abel transitions}
\author{Etsuo Kato}
\date{1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Let \(A,B\) be increasing analytic Abel coordinates for two distinct exponential maps. We prove that the ordered additive real group with transition \(A\circ B^{-1}\) remains d-minimal after adjoining all restricted analytic functions and all relations on the integers. This resolves the multiplication question for analytic pairs. No admissible transition defines ordinary multiplication on its time line. The proof extends a regular-zero bound to a smooth conjugacy by recovering successive exponential scales from a finite jet. A bounded shift formula then represents all unit profiles in one exponentially bounded o-minimal structure. Removing the limiting drift and retaining its restriction to one period gives an o-minimal reduct from which adjoining the integers recovers the original structure. Keeping \(B\) analytic, we construct a smooth coordinate for the other map that is jointly definable with \(B\) in an o-minimal expansion of the real field. A different smooth choice with flat drift recovers multiplication.

\textbf{MSC 2020.} 03C64, 39B12.
\end{abstract}

\section{Statement and strategy}\label{statement-and-strategy}

Let \(E_r(x)=e^x-r\), \(p\ne q\) real, \(E=E_q\), \(\delta=p-q\), and \(I=(c,\infty)\) invariant under both maps. An admissible pair consists of functions \(A,B\) real analytic near \([c,\infty)\) with positive derivatives on \(I\) satisfying \[
 A\circ E_p=A+1,\qquad B\circ E=B+1
\] on \(I\). Their ranges on \(I\) are open right rays by iteration. Put \(X=B^{-1}\) and \(H=A\circ X\) on \(B(I)\). Only the graph of this partial function is named. All definability allows real parameters.

\textbf{Theorem 1.1.} Let \(\mathcal M=(\mathbb R,<,+,H)\). Add all restricted analytic functions on compact boxes and predicates for all subsets of \(\mathbb Z^m\), for every \(m\ge1\), obtaining \(\mathcal M^\natural\). For every definable family of unary sets \(D_a\) in this expansion there is an integer \(r\), independent of \(a\), such that \[
 (\partial D_a)^{(r)}=\varnothing ,
\] where the superscript iterates the accumulation-point operation. In particular the expansion is d-minimal, and neither it nor \(\mathcal M\) defines multiplication on the time line.

Here d-minimality means that each unary fiber is the union of an open set and finitely many discrete sets, with the number bounded uniformly in the parameters. This is equivalent over the reals to the stated boundary condition. To see why d-minimality implies the boundary condition, write each fiber as an open set together with finitely many discrete sets. Its boundary is contained in the union of the boundary of the open set and the closures of those discrete sets. Each of these closed sets is nowhere dense. The boundaries thus have empty interior, so applying d-minimality to the definable family of boundaries gives a uniform bound \(N\) on the number of discrete sets in a decomposition of each boundary. A closed union \(K\) of \(N\) such sets has \(K^{(N)}=\varnothing\). Indeed, near any \(x\in K\) one layer contributes only \(x\). On the punctured neighborhood, induction in the relative topology leaves nothing after \(N-1\) steps, so the next step removes \(x\) as well. The empty union starts the induction. The converse follows by taking successive differences of the closed derivatives as in \S{}4.

We call the real line carrying the variable \(t\) of \(H\) the time line. Its multiplication is the ordinary map \((t,u)\mapsto tu\). The displacement is \(H(t)-t\), the unit profiles are \(\theta\mapsto H(j+\theta)-j\) for late integers \(j\) and \(0\le\theta<1\), and the limiting drift is \[
 P(t)=\lim_{n\to\infty,\ n\in\mathbb N}(H(t+n)-t-n).
\] Proposition 5.1 proves existence and identifies an o-minimal reduct of \(\mathcal M\) which recovers \(\mathcal M\) upon adjoining \(\mathbb Z\).

Theorem 1.1 answers the multiplication question of \cite{G,G3} negatively for every admissible pair. For \(p\ne q\), the half-line theorem \cite[Theorem 6.6]{T} gives a nowhere real analytic, hence nonconstant, limiting drift. The additive criterion \cite[Proposition 1.2]{G} then defines \(\mathbb Z\) in \(\mathcal M\). We give the period argument in the proof of Proposition 5.1. The interpreted field of \cite{G3} is compatible with our conclusion because interpretation need not identify its elements definably with their numerical values on the time line. Proposition 2.2 of \cite{G9} excluded multiplication and nontrivial eventual invariance under a sparse interpolation hypothesis. We construct that interpolation, obtain d-minimality with arbitrary integer relations, and extend the invariant-set exclusion to this expansion in Corollary 4.3.

There are two distinct questions about a pair of coordinates. By \cite[Corollary 8.4]{CKP}, no o-minimal expansion of the real field defines both analytic coordinates on tails when \(p\ne q\). Theorem 1.1 concerns the single transition \(H\) over the ordered additive group. In \S{}5 we show that removing its drift also gives a smooth replacement for \(A\) that can be defined together with \(B\) in one o-minimal expansion of the real field (Corollary 5.4).

The relevant precedents are expansions by sparse sets \cite{FS}, fast sequences \cite{FM} and iteration sequences \cite{MT}. For our orbit the fast-sequence hypothesis fails already for the definable successor function \(E\), since \(E(w_k)/w_{k+1}=1\). We use the iteration result of \cite{G10} allowing arbitrary relations. The coding of an integer part and a fractional part is related to \cite{KTTT} and \cite[\S{}2]{Wa}. Here the fractional output depends on the integer input through a whole family of profiles.

The proof of Theorem 2.1 builds on the ultrapower argument, Hermite interpolation and comparison of ranks in \cite[\S{}\S{}4--5]{CKP}. The adaptation in \cite[\S{}2]{G10} handles finite Abel shifts by using differences of coordinate values and treating exponential inputs simultaneously. Here we also include the conjugacy from \cite{G8}. Lemma 2.3 recovers successive exponential scales from an approximate finite jet of that conjugacy. Sections 2.3--2.4 separate those scales from the logarithmic scales and combine the two interpolations without losing rank. The ordered-group counterexample in \cite{G10} is not used.

\section{A regular-system bound with conjugacy}\label{a-regular-system-bound-with-conjugacy}

Take \(x_*\) sufficiently large with \(E(x)>x+1\) for \(x\ge x_*\). By \cite[Lemma 2.1 and Theorem 1]{G8} and \cite[Lemma 1.1]{G9} there is a smooth increasing conjugacy \(g=\mathrm{id}+\kappa\) with \(g'>0\) on the ray such that \[
 g(E(x))=E_p(g(x)). \tag{1a}
\] Substituting \(g=\mathrm{id}+\kappa\) into (1a), dividing by \(e^x\) and taking logarithms gives \[
 \kappa(x)=\log(1+e^{-x}(\delta+\kappa(E(x)))), \tag{1b}
\] and for every fixed integer \(r\ge0\) one has \[
 \kappa^{(r)}(x)=O_r(e^{-x/4}). \tag{1c}
\] Estimate (1c) follows by summing the successive derivative differences in \cite{G8} using \(E^{\circ j}(x)\ge x+j\). The inverse-branch construction of \cite[Lemma 2.1]{G8} uses only \(p,q\) on sufficiently late rays. In particular \(\kappa(x)\sim\delta e^{-x}\).

Use the restricted Denjoy--Carleman class \(\mathcal C\) from \cite{G8}, including compact restrictions of the derivatives of \(g\). Its weights are \[
 M_m=m!\sup_{y\ge1}(\Lambda(y)/y)^m e^{-(y-1)/4},\qquad
 \Lambda(y)=y\ (1\le y\le e),\quad \Lambda(y)=y\Lambda(\log y)\ (y>e).
\] On each compact box, derivatives of total order \(m\) are bounded by \(C^{m+1}M_m\) for some \(C\). The sequence \(M_m/m!\) is log convex by its supremum representation. The bound \(M_{m+1}/M_m\le\Lambda(4(m+1))/4\le4(m+1)^2\) of \cite{G8} yields closure under differentiation and the quasianalytic divergence criterion, since \(1/\Lambda\) has equal positive integrals on successive fundamental intervals of \(\exp\). Thus \(T=\mathrm{Th}(\mathbb R_{\mathcal C})\) is o-minimal and polynomially bounded with exponent field \(\mathbb Q\) by \cite[Theorems 1 and 5.4]{RSW}. It contains restricted analytic functions.

Use the family of \cite[\S{}2.1]{G10} with the following explicit modifications. Put \(\varphi(t)=t/\sqrt{1+t^2}\), \(\chi(t)=x_*+1+t^2\), \(\upsilon(t)=t^2/(1+t^2)\) and \(\Phi(x,u)=X(B(x)+u)\) for \(x\ge x_*\), \(0\le u\le1\). For real affine forms \(\mu,\nu,\mu_i\) put \(s=\chi(\mu)\), \(y=\Phi(s,\upsilon(\nu))\). Generate a real algebra on \(\mathbb R^N\) by polynomials and \[
 f(\varphi(\mu_1),\ldots,\varphi(\mu_d)),\quad
 (1+\mu^2)^{-1/2},\quad e^\mu,\quad y,\quad
 B^{(r)}(s),B^{(r)}(y),\quad \kappa^{(j)}(s),\kappa^{(j)}(y)
\] where \(f\in\mathcal C\) near the cube \([-1,1]^d\), \(r\ge1\) and \(j\ge0\). Take quotients with nowhere-zero denominators to obtain \(\mathcal G_N\).

Work in a nonprincipal ultrapower \(\mathbb F\) of the reals over \(\mathbb N\) with standard functions extended. Let \(\mathcal O\) be its finite elements and \([u]=u+\mathcal O\). Positive infinite \(x,y\) are equivalent if \(B(x)-B(y)\) is finite, equivalently each is bounded by a standard iterate of \(E\) applied to the other. For a tuple \(a\) count the distinct equivalence classes of infinite \(|a_i|\) and \(1/|a_i|\), skipping zero denominators, and write \(c(a)\) for this count.

\textbf{Theorem 2.1 (regular systems).} If \(a\in\mathbb F^N\) is a common zero of \(N-k\) standard members of \(\mathcal G_N\) with independent differentials there, \(0\le k\le N\), then \(c(a)\le k\).

Write \(D(\xi)=\operatorname{dcl}_T(\mathbb R,\xi)\) and \(V(\xi)=\{[\log|v|]:v\in D(\xi)^\times\}\), a rational vector space by products and rational powers. Write \(\Delta(\xi)=\dim_{\mathbb Q}V(\xi)\). Logarithms here are external.

\textbf{Fact 2.A (inputs from \cite{G10}).} Write \(Lx=\log(x+q)\), with superscripts denoting iteration, and \(W=-\log B'\). We record the results used below for a single analytic coordinate \(B\) with \(B'>0\) and \(B(E(x))=B(x)+1\) on an invariant tail.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  By \cite[Lemma 2.3]{G10}, \(W(x)=Lx+W(Lx)=Lx+O(L^2x)\), \(B'(x)=x^{-1+o(1)}\) and \(B^{(r)}(x)=O_r(x^{-r})\) for fixed \(r\ge1\).
\item
  For positive infinite centers \(c_i\) with \(L^a c_i-L^b c_j\) infinite whenever \(i\ne j\) and \(a,b\ge0\) are standard, the classes \([L^jc_i]\) for \(j\ge1\) and \([W(c_i)]\) for all centers are rationally independent \cite[Lemma 2.6]{G10}. Denote their span by \(\mathcal T\).
\item
  Given finitely many exponential inputs, select a basis of their classes modulo \(\mathcal T\) from the list. Only finitely many logarithm depths occur in the residuals. Taking \(M\) at least as large as all these depths, append \(L^j c_i\) for \(1\le j\le M\) to the selected inputs. Together with \(W(z_i)\) and \(L^jz_i\) for \(z_i=L^M c_i\), \(j\ge1\), the resulting list is independent modulo finite elements. Each input differs by a finite quantity from a rational combination of the enlarged list and the \(W(z_i)\) alone. This follows by replacing \(W(c_i)\) by \(\sum_{j=1}^M L^jc_i+W(z_i)\) \cite[\S{}2.3]{G10}.
\item
  If \(s\) is positive infinite and \(s,W(s),a_1,\ldots,a_d\in D(\xi)\), \(d\ge1\), with \(a_1=B'(s)\) and \(a_j=B^{(j)}(s)+O(s^{-d-1})\) for \(2\le j\le d\), then \([W(s)]\) and \([L^js]\) for \(1\le j\le d+1\) belong to \(V(\xi)\) \cite[Lemma 2.5]{G10}. The recovery uses real algebraic operations available also in our larger base.
\end{enumerate}

\textbf{Fact 2.B (iteration samples, \cite[Theorem 4.1]{G10}).} In an exponentially bounded o-minimal expansion of the real exponential field, let \(\sigma\) be definable and increasing on an invariant right ray with \(\sigma^{\circ2}(t)>\exp t\) eventually. For a strictly increasing orbit \(w_{k+1}=\sigma(w_k)\) tending to infinity let \(\Omega=\{w_k:k\ge0\}\). For each base-definable \(F:\mathbb R^d\to\mathbb R\) the closure of \(F(\Omega^d)\) has empty \((d+1)\)-st derivative. After naming every subset of every finite power of \(\Omega\), each definable unary family has a finite bound on the number of boundary derivatives needed to reach the empty set, uniform in the parameters. In particular the expansion is d-minimal.

To see the sparsity consequence, observe that any interval of positive length in the closure of such an image would survive every finite derivative. Thus each image is nowhere dense. In particular, every such image has empty interior, as required for sparsity of \(\Omega\) relative to the base in \cite{FS}.

\subsection{The upper bound over the larger base}\label{the-upper-bound-over-the-larger-base}

\textbf{Lemma 2.2.} If \(\xi\) satisfies \(a\) independent standard \(T\)-definable \(C^1\) equations in \(b\) variables on an open definable domain, then \(\Delta(\xi)\le b-a\).

\emph{Proof.} Take an elementary extension of the \(T\)-reduct containing \(\omega\) larger than every element of \(\mathbb F\) by compactness. Put \(M_0=\operatorname{dcl}_T(\mathbb R,\omega)\) and \(M_1=\operatorname{dcl}_T(M_0,\xi)\). Definable choice makes these elementary substructures. The convex hulls of \(\mathbb R\) are proper valuation rings since they omit \(\omega\). They are \(T\)-convex by boundedness of continuous parameter-free definable total functions on standard compact intervals. They agree on the smaller field, so the inclusion of pairs is elementary \cite[\S{}5, p. 60, following Fact 5.2]{Ka}.

Write \(v\) for this valuation and \(\Gamma_i\) for the value groups. Every nonzero \(f(\omega)\) in \(M_0\) comes from a real-parameter definable unary function eventually nonzero. The one-variable asymptotic in the proof of \cite[Theorem 5.4]{RSW}, applied at reciprocal argument, gives \(f(t)\sim ct^r\) with \(c\ne0\) and \(r\in\mathbb Q\). Hence \(\Gamma_0=\mathbb Q v(\omega)\). For \(d\in D(\xi)^\times\subset\mathbb F^\times\), \(\omega>(n|d|)^{1/r}\) for every positive standard integer \(n\) and rational \(r>0\). Applying this also to \(1/d\) shows that \(v(D(\xi)^\times)\cap\Gamma_0=0\). Two nonzero elements of \(\mathbb F\) have equal value precisely when their absolute logarithms \(\log|d|\) differ by a finite element. Therefore \(V(\xi)\) embeds linearly into \(\Gamma_1/\Gamma_0\).

Fix the coordinates outside an invertible \(a\)-column minor. The regular solutions in the other coordinates form discrete definable fibers over the reals by the inverse function theorem. O-minimal uniform finiteness gives a standard bound and each solution in the extension can be selected by its lexicographic number. Consequently the rank in the original language satisfies \(\operatorname{rk}_T(M_1/M_0)\le b-a\), also immediate for \(a=0\). The Wilkie inequality \cite[Theorem C]{vdD} (see also \cite[Fact 1.4]{EHM}), dropping the nonnegative residue term, gives \[
 \Delta(\xi)\le\dim_{\mathbb Q}(\Gamma_1/\Gamma_0)\le\operatorname{rk}_T(M_1/M_0)\le b-a.
\] Here \(T\) is polynomially bounded and its field of exponents is \(\mathbb Q\). The correction \cite{vdD-c} to \cite{vdD} concerns, in particular, the attempted residue-field action on the value group in \S{}6 and the withdrawal of \S{}6.5. Theorem C in the power-bounded case is unchanged. We use only rational scalar multiplication on the divisible ordered value groups. Only real parameters are allowed in the original equations. \(\square\)

\subsection{Recovering exponential scales}\label{recovering-exponential-scales}

\textbf{Lemma 2.3.} Let \(Y\) be positive infinite, \(x_j=E^{\circ j}(Y)\) and \(e_j^*=e^{-x_j}\). Suppose for \(0\le r\le d\) that \[
 |\widehat k_r-\kappa^{(r)}(Y)|\le 1/x_i\qquad\text{for every standard }i\ge0.
\] Then \([x_0],\ldots,[x_d]\in V(\widehat k)\).

\emph{Proof.} For independent variables \(e_0,\ldots,e_d\) define \(F_j\) by composing \(u\mapsto\log(1+e_i(\delta+u))\) starting at zero with \(i=j,j-1,\ldots,0\). Put \(F_{-1}=0\). On a fixed small positive box define \[
 \nu_j=(e_0\cdots e_{j-1})^{-1},\quad
 \mathcal D=-\sum_{j=0}^d\nu_je_j\partial_j,\quad
 \Theta_r=\mathcal D^r F_d.
\] All these expressions are definable using restricted logarithms. Along \(e=e^*\), \(dx_j/dY=\nu_j\) and \(de_j^*/dY=-\nu_je_j^*\), so iteration gives the actual derivatives along the curve.

The analytic difference \(F_j-F_{j-1}\) vanishes whenever any one of the first \(j+1\) variables vanishes. Dividing its convergent series by their product yields \(e_j\nu_j^{-1}h_{j0}\) with \(h_{j0}(0)=\delta\). Put \(R_j=-\sum_{i\le j}(\nu_i/\nu_j)e_i\partial_i\) and \(b_j=\sum_{i<j}\nu_i/\nu_j\). All coefficients extend analytically to zero since the ratios are products. Using \(\mathcal D\nu_j=\nu_j^2b_j\) gives \[
 \mathcal D^r(F_j-F_{j-1})=e_j\nu_j^{r-1}h_{jr},\qquad
 h_{j,r+1}=R_jh_{jr}+((r-1)b_j-1)h_{jr}. \tag{2}
\] Thus \(h_{jr}(0)=(-1)^r\delta\). Applying \(e_i\partial_i\) multiplies the prefactor by \(1-r\) for \(i<j\) and by 1 for \(i=j\), with the additional differentiated factor \(e_i\partial_i h_{jr}\). Terms with \(i>j\) vanish. For \(j>i\) the ratio of prefactors along the curve is \[
 \exp\left(-x_j+x_i+(r-1)\sum_{l=i}^{j-1}x_l\right)=o(1).
\] Summing and dividing by \(e_i^*\) gives \(\partial_i\Theta_r(e^*)=(-1)^r\delta\nu_i^{r-1}(1+o(1))\). Multiply column \(i\) by \(\nu_i\). Every inversion in a determinant permutation can be removed with an infinite gain since \(\nu_j/\nu_i\) is infinite for \(j>i\), including \(i=0\). Therefore \[
 \det D\Theta(e^*)=(-1)^{d(d+1)/2}\delta^{d+1}\prod_{i=0}^d\nu_i^{i-1}(1+o(1)).
\]

Write \(t=e_d^*\). Replacing the terminal zero by \(\kappa(x_{d+1})\) gives the exact value by (1b). The difference factors as that terminal value times an analytic function of all inputs near zero. Every derivative through order \(d\) retains a terminal value or derivative. The derivatives of \(x_j\) of fixed positive order for \(j\le d+1\) are polynomials in earlier exponentials by differentiation of the recurrence, hence \(O(t^{-N})\) for some fixed \(N\). Thus by (1c) the truncation error in the jet is \(O(t^{-N}e^{-x_{d+1}/4})=o(t^A)\) for every fixed \(A>0\). The assumed error has the same last bound by taking \(i=d+2\).

On the closed sup-norm ball of radius \(t/2\) around \(e^*\) all variables are at least \(t/2\). Formula (2) bounds the first two derivatives by a fixed inverse power of \(t\) and the determinant calculation does the same for the inverse Jacobian at the center. Take a common operator-norm bound \(K_*=t^{-N}\), increasing \(N\ge1\) if necessary, and \(\rho=t^{2N+3}\). For \(J=D\Theta(e^*)\) the map \(v\mapsto v-J^{-1}(\Theta(v)-\widehat k)\) has Lipschitz constant at most \(K_*^2\rho<1/2\) on the smaller closed ball of radius \(\rho\), and moves its center by at most \(\rho/2\). This is the transfer of the real contraction argument applied to representatives, with invertibility throughout the smaller ball by the same derivative bound. It gives a regular solution \(\widetilde e\) with \(\widetilde e_i/e_i^*=1+o(1)\). In the entire fixed open box the regular solutions form uniformly finite fibers. Selecting this solution by its standard lexicographic index uses only \(\widehat k\) and real parameters. Thus \(\widetilde e_i\in D(\widehat k)\) and \([\log \widetilde e_i]=-[x_i]\). \(\square\)

\subsection{Separating the forward orbits}\label{separating-the-forward-orbits}

\emph{Proof of Theorem 2.1.} Assume \(c(a)>0\). Clear denominators and use the graph construction of \cite[\S{}2.3]{G10}. In detail, adjoin the arguments \(s\), the outputs \(y\) by \(B(y)-B(s)=\upsilon(\nu)\), and the infinite magnitudes and reciprocal magnitudes with the sign at the point fixed. These graph rows have nonzero pivots. Only the displayed differences use undifferentiated \(B\), and their arguments are in the same class if infinite. Finite evaluations restrict to standard compact intervals. Adjoining graphs preserves variables minus rank, and identities on retained graphs preserve rank since the restricted differentials agree on the common tangent space.

List all infinite arguments, including those of \(\kappa\), and added magnitudes as \(u_l\). Let \(C\ge c(a)\) count their classes. As in \cite[\S{}2.3]{G10}, group arguments when \(L^bu-L^cv\) is finite for some standard depths. This refines the class relation by Fact 2.A(1) and is transitive by further common logarithms. Choose a representative per group, increase the depths on its side to their maximum, and obtain \(m\) centers \(c_i\) with \[
 L^{b_l}u_l=c_{i(l)}+O(1).
\] Add the logarithm graphs \(e^v-q=u\) up to these depths. Write \(\mathcal T\) for the rational span of the independent family \[
 [L^jc_i]\ (j\ge1),\qquad[W(c_i)] \quad(1\le i\le m) . \tag{3}
\] Independence follows from Fact 2.A(2).

For indices \(l\) of infinite \(\kappa\) arguments put \(p_{lj}=E^{\circ j}(L^{b_l}u_l)\) for \(j\ge0\). Group these indices again by common center and finite differences \(p_{lj}-p_{l'j}\) at \textbf{all} standard heights. This is an equivalence relation. Write \(p_{\gamma j}\) for one representative per new group. There is a standard \(J_0>\max b_l\) such that the family (3) together with all \([p_{\gamma j}]\) for \(j\ge J_0\) is independent.

Indeed a ratio bounded above and below by positive standard constants gives finite difference after one logarithm. For two forward points apply \(L\) as many times as the larger height. Distinct centers would then be equivalent, and distinct heights over one center would give finite difference between that center and a proper iterated logarithm. At equal heights over one center distinct groups have infinite difference at some height and therefore separated ratios from the next height on, since \[
 (p_{\gamma,j+1}+q)/(p_{\gamma',j+1}+q)
 =\exp(p_{\gamma j}-p_{\gamma'j}).
\] Only finitely many pairs need be considered. Against \(L^a c_{i'}\), \(a\ge1\), applying \(L^j\) to both terms would compare a center with \(L^{a+j}c_{i'}\), again impossible. In a finite relation expand \(W(c_i)=\sum_{j=1}^J L^jc_i+W(L^Jc_i)\) beyond all explicit depths. Each remainder is asymptotic to \(L^{J+1}c_i\) by Fact 2.A(1). A largest surviving term cannot cancel. This proves independence.

Let \(\mathcal P_{\ge J}\) be the span of the forward classes at heights at least \(J\). Add provisionally to the list of exponential inputs all \(p_{lj}\) with \(b_l\le j<J_0\), and let \(U_1\) span the classes of this list. Expand a finite basis of \[
 U_1\cap(\mathcal T\oplus\mathcal P_{\ge J_0})
\] in the independent family. Take \(M'\ge J_0\) strictly beyond its finite forward support. Now adjoin the graphs \[
 p_{l,j+1}=e^{p_{lj}}-q,\qquad b_l\le j<M'.
\] Each adds one variable and one row. If \(U_0\) spans the classes of all inputs now present, then \[
 (U_0+\mathcal T)\cap\mathcal P_{\ge M'}=0. \tag{4}
\] Indeed \(U_0\) lies in \(U_1\) plus the forward span between \(J_0\) and \(M'-1\), by finite differences within a group. In a relation with the late tail, the \(U_1\) part belongs to the displayed intersection used to choose \(M'\), hence has no late support. Independence proves (4). When no infinite conjugacy arguments occur, omit the entire forward construction.

For \(v=E(u)\) rewrite \(\kappa(u)=\log(1+(\delta+\kappa(v))/(v+q))\). To rewrite order \(r\) apply \[
 (v+q)\left(\partial_v+\sum_{j<r}K_{j+1}\partial_{K_j}\right)
\] \(r\) times to the same expression with \(K_0\) replacing \(\kappa(v)\), then substitute \(K_j=\kappa^{(j)}(v)\) for \(0\le j\le r\). Iteration uses only terminal jets, rational operations and logarithms restricted near 1. The identities hold on retained graphs, so the rank is unchanged.

\subsection{Simultaneous replacement and count}\label{simultaneous-replacement-and-count}

Apply the input selection of Fact 2.A(3) \textbf{after} the forward graphs. Choose input representatives \(g_b\) for a basis modulo \(\mathcal T\), then a common \(M\ge1\) covering all depths in the residual representations in (3). Add the graphs for \(L^jc_i\) up to \(M\) and append their inputs to the selected list, now of length \(h\). With \(z_i=L^M c_i\), every input \(f\) has \[
 R_f=f-\sum_b\alpha_{fb}g_b-\sum_i\gamma_{fi}W(z_i)\in\mathcal O
\] for rational coefficients. The classes of \(g_b,W(z_i),L^jz_i\) for \(j\ge1\) are jointly independent by the triangular basis change of Fact 2.A(3). They lie in \(U_0+\mathcal T\), so (4) gives joint independence with the entire late forward family. No later choice adds exponential inputs.

Use the restricted logarithm recursion of \cite[\S{}2.3]{G10} to write \(L^{M+b_l}u_l=z_{i(l)}+v_l\) with \(v_l\) finite. This replaces each zero-order value in a difference by \(M+b_l+B(z_{i(l)}+v_l)\), and positive derivatives by repeated differentiation of \(B(u)=1+B(Lu)\), using \(L^{(j)}(u)=(-1)^{j-1}(j-1)!/(u+q)^j\) for \(j\ge1\). At this point there are \(n\) variables and \(n-k\) independent rows.

Apply \cite[Lemmas 2.7--2.8]{G10} to the \(B\) terms and exponentials. More explicitly, let \(r_0\) be the largest required \(B\) order or zero. At each center interpolate \(B(z_i+v)\) at zero and the distinct offsets through order \(r_0+1\), giving degree bound \(d_i\) equal to total multiplicity minus one. Put \(D_0=\sum_i d_i\). Use the free derivative coefficients \(a_{ir}\), \(1\le r\le d_i\), the coordinates \(w_i=W(z_i)\), the \(m-C\) differences of center values from one reference per class and \(Y_b=e^{g_b}\). This contributes \(D_0+2m-C+h\) coordinates. Replace each exponential by \(\exp(R_f)\prod_b Y_b^{\alpha_{fb}}\prod_i a_{i1}^{-\gamma_{fi}}\) with the \(w_i\) variables in \(R_f\). The residual is restricted to a standard compact interval, with its differential retained. The lift in \cite[Lemma 2.8]{G10} works for arbitrary variations of \textbf{all} \(n\) coordinates, including the forward graphs.

For clarity, use \(P_i^+(v)=\sum_{r=1}^{d_i}a_{ir}v^r/r!\) and \(\beta_i=B(z_i)-B(z_{i_*})\) for the reference \(i_*\) of the class, setting \(\beta_{i_*}=0\). Use \(\beta_i+P_i^+(v)\) in differences and \((P_i^+)^{(r)}(v)\) for positive orders. With \(a_{i,d_i+1}=0\), prescribe \[
\begin{aligned}
 \dot a_{ir}&=a_{i,r+1}\dot z_i,&\dot w_i&=-\dot a_{i1}/a_{i1},\\
 \dot\beta_i&=a_{i1}\dot z_i-a_{i_*1}\dot z_{i_*},&
 \dot Y_b&=Y_b\dot g_b .
\end{aligned}
\] Differentiating the substituted polynomial gives \(B'(z_i+v)(\dot z_i+\dot v)-a_{i_*1}\dot z_{i_*}\) at each node, so the reference term cancels. For positive orders through \(r_0\) the extra interpolated derivative likewise gives the exact variation. In the logarithmic differential of the exponential replacement the terms involving \(\dot w_i\) and \(\dot a_{i1}/a_{i1}\) cancel, leaving \(\dot f\). This requires no agreement of \(\dot w_i\) with \(W'(z_i)\dot z_i\) when \(r_0=0\). In particular both \(\dot a_{i1}\) and \(\dot w_i\) vanish for \(d_i=1\).

On a fixed compact offset interval the interpolation error has \(d_i+1\) zeros counted with multiplicities and derivative of order \(d_i+1\) bounded by \(O(z_i^{-d_i-1})\) by Fact 2.A(1). Repeated Rolle and mean value estimates give \(a_{ir}=B^{(r)}(z_i)+O(z_i^{-d_i-1})\) with exact equality to the derivative for \(r=1\).

Let \(r_1\) be the largest required conjugacy order, taking zero if necessary. In group \(\gamma\) put \(Y=p_{\gamma M'}\). Interpolate \(\kappa(Y+v)\) at the distinct offsets \(p_{lM'}-Y\) including zero, through order \(r_1+1\). Write the polynomial as \[
 Q_\gamma(v)=\sum_{j=0}^{d_\gamma}k_{\gamma j}v^j/j!,
 \qquad d_\gamma+1=(r_1+2)\#\{\text{distinct offsets}\}.
\] For every standard \(i\) the diameter of the offsets is \(o(1/E^{\circ i}(Y))\). Indeed the difference after \(i+2\) further steps is finite. Applying \(L\) once bounds the preceding difference by \(O(1/E^{\circ(i+2)}(Y))\) by the mean value theorem, and all remaining inverse steps are contractions. On the smallest interval containing the nodes the error has \(d_\gamma+1\) zeros counted with multiplicity. Repeated Rolle and the bounded derivative of order \(d_\gamma+1\) give an error at zero in every order through \(d_\gamma\) bounded by a standard constant times the diameter for diameter at most one. For one node these errors vanish. Hence the coefficients satisfy the hypothesis of Lemma 2.3.

Add all \(D'=\sum_\gamma(d_\gamma+1)\) coefficients as free coordinates including constants. Replace the terminal jets by \(Q_\gamma^{(r)}(p_{lM'}-Y)\) and prescribe \[
 \dot k_{\gamma j}=k_{\gamma,j+1}\dot Y,\qquad k_{\gamma,d_\gamma+1}=0.
\] The total variation is \(Q_\gamma^{(r+1)}(p_{lM'}-Y)\dot p_{lM'}\) by cancellation of \(\dot Y\). This is exact through \(r=r_1\), including when nodes agree in value but their variations differ. The two lifts assign disjoint new coordinates to the same arbitrary old variation. Thus composing the new differential with the lift gives the old differential and all \(n-k\) rows remain independent.

The replaced rows are \(T\)-definable on standard open domains containing the point \(\xi\) in the extension. Lemma 2.2 gives the upper bound below. Each \(Y_b\) supplies \([g_b]\). By Fact 2.A(4) the coefficients at \(z_i\) together with \(z_i,w_i\) give \(d_i+2\) classes, namely \([W(z_i)]\) and \([L^jz_i]\) for \(1\le j\le d_i+1\). The recovery argument in \cite[Lemma 2.5]{G10} uses only field operations and selection of real algebraic roots, both available over \(D(\xi)\). Lemma 2.3 supplies the \(D'\) independent forward classes at heights \(M',\ldots,M'+d_\gamma\) in each group. Consequently \[
 h+D_0+2m+D'\le\Delta(\xi)\le k+D_0+2m-C+h+D'.
\] Thus \(c(a)\le C\le k\). \(\square\)

\section{The ambient structure}\label{the-ambient-structure}

\textbf{Theorem 3.1.} \(\mathcal S=(\mathbb R_{\mathcal C},\exp,\Phi,g|_{[x_*,\infty)})\) is o-minimal and exponentially bounded.

\emph{Proof.} The inverse function theorem extends \(\Phi\) locally across the time endpoints. We check \cite[\S{}7.1, conditions (G1)--(G3)]{CKP}. In every positive arity our total smooth functions form an algebra containing all real polynomials. A nowhere-zero quotient has a nowhere-zero numerator, so its reciprocal is allowed. Pullback along any affine map between positive arities preserves the generators and nonvanishing denominators. These are the geometricity conditions. Partial differentiation preserves the family by the chain and quotient rules, the inclusion of all orders of the conjugacy derivatives, closure of \(\mathcal C\) under differentiation, \(\varphi'(t)=(1+t^2)^{-3/2}\) and \(\Phi_x=B'(x)/B'(\Phi)\), \(\Phi_u=1/B'(\Phi)\). Its expansion is interdefinable with \(\mathcal S\). Indeed \(B'=1/\partial_u^+\Phi(\cdot,0)\), where the superscript \(+\) denotes the right derivative, and higher derivatives are definable by limits. Conversely invert \(\varphi\) on the open cube after scaling a slightly larger box. The ranges of \(\chi,\upsilon\) leave only the endpoint \(\Phi(x,1)=E(x)\) and a compact initial strip, supplied by restricted functions.

We detail why \cite[proof of Theorem 3.1]{G10} transfers. Theorem 2.1 forbids a regular real zero with \(k+1\) selected coordinate magnitudes or reciprocal magnitudes satisfying \(s_1>M\), \(s_{i+1}>E^{\circ M}(s_i)\) for a sufficiently large fixed \(M\). Otherwise take a sequence with \(M\to\infty\) in the ultrapower. The remaining condition, \(0\)-regularity, asks that for every square map of members and every real target only finitely many points in the fiber have invertible derivative. For a square system subtract an arbitrary fixed target. With \(k=0\) the bound applies to each coordinate, so the regular points of the fiber form a bounded set. An infinite such set would have a convergent sequence of distinct points. Translate its limit to zero by affine pullback. On a subsequence some fixed coordinate is nonzero and tends to zero, contradicting the same bound for its reciprocal in the translated system. This proves \(0\)-regularity. The algebra, affine pullback and reciprocal properties above give geometricity, so \cite[Theorem 7.3]{CKP} gives o-minimality.

For the growth assertion put \(S_n=\{f^{-1}(0):f\in\mathcal G_n\}\). These sets are closed and include all real algebraic sets. Products of functions give unions, sums of squares give intersections, and using disjoint coordinate blocks gives Cartesian products. Affine pullbacks provide permutations and sections. The number of components of affine sections of a fixed set is uniformly bounded by o-minimality. Thus \(S\) is a closed o-minimal W-structure \cite[Definitions 4.1--4.2]{BS}. For \(f^{-1}(0)\) use \(f\) itself as smooth witness, since its graph is cut out by \(y-f(x)\). This verifies determination by smooth functions \cite[Definition 6.1]{BS}. The differential rings \(M_n(S)\) of \cite[Definition 6.5]{BS} lie in \(\mathcal G_n\) since the required extra reciprocals have positive polynomial denominators. By \cite[Definition 4.4 and Theorems 4.11 and 7.11]{BS} the Charbonnel closure contains the function graphs and real algebraic sets and is closed under Boolean operations, products and projections. It therefore contains every definable set.

Let \(Z\) be the graph of the absolute value of a continuous definable function on a closed right ray. It is nonempty, closed and has empty interior, so \(\partial Z=Z\). Applying \cite[Theorem 6.11]{BS} with \cite[Definitions 6.3--6.6]{BS} gives an integer \(\ell\ge1\) and finitely many maps \(F_j:\mathbb R^{2+\ell-1}\to\mathbb R^\ell\) with components in \(\mathcal G_{\ell+1}\). For successively sufficiently small positive \(\rho,\varepsilon_1,\ldots,\varepsilon_\ell\) in that order, each \(a\in Z\) with \(\|a\|\le1/\rho\) admits an index \(j\), a point \(b\in\mathbb R^2\) and \(u\in\mathbb R^{\ell-1}\) such that \[
 \|b-a\|<\rho,\qquad F_j(b,u)=\varepsilon.
\] Indeed only upper approximation of the boundary on bounded sets is needed. An empty union cannot approximate the nonempty boundary, and each constituent uses one fewer auxiliary variable than perturbations. Each threshold may depend on all previous choices.

Treating the perturbations as variables gives \(2\ell+1\) variables and \(\ell\) independent equations by the block \(-I_\ell\). Choose a common \(M\) for the finitely many systems with \(k=\ell+1\) and selected quantities \(|b_1|,|b_2|,1/\varepsilon_1,\ldots,1/\varepsilon_\ell\). If a graph point \((t,y)\) has \(t>M+1\) and \(y>1+E^{\circ M}(t+1)\), choose a sufficiently small approximation radius \(\rho<1\) with reciprocal exceeding the norm of the point, then successively choose perturbations below their thresholds with reciprocals exceeding \(E^{\circ M}(y+1)\) and thereafter \(E^{\circ M}\) of the preceding reciprocal. Approximation gives a forbidden regular zero. This bounds the graph since \(E\le\exp^{\circ2}\) eventually. Unary functions are continuous on a tail by o-minimality. \(\square\)

\section{From the orbit to the time line}\label{from-the-orbit-to-the-time-line}

Choose a sufficiently large integer \(n_0\) and set \(w_k=X(n_0+k)\) for \(k\ge0\), \(\Omega=\{w_k:k\ge0\}\). Require \(w_0>0\), \(X(n_0-1)>x_*\), \(g(z)>c\) for \(z\ge X(n_0-1)\), and \(g^{-1}(y)>x_*\) with \(|B(g^{-1}(y))-B(y)|<1/2\) for \(y\ge w_0\). These hold simultaneously since \(g^{-1}(y)-y\to0\) and the first derivative of \(B\) is bounded by Fact 2.A(1). Then \(w_{k+1}=E(w_k)\), \(w_k\to\infty\) and \(E^{\circ2}>\exp\) eventually. By Theorem 3.1 and Fact 2.B the expansion \(\mathcal S^\sharp\) by all relations on \(\Omega\) has the uniform finite boundary derivative property of Theorem 1.1.

\textbf{Lemma 4.1 (unit profiles).} A single bounded \(\mathcal S\)-definable function \(G:[0,1)\times[w_0,\infty)\to\mathbb R\) satisfies \[
 G(\theta,w_k)=H(n_0+k+\theta)-n_0-k\qquad(0\le\theta<1,\ k\ge0). \tag{5}
\]

\emph{Proof.} For \(w\ge w_0\) put \(y=\Phi(w,\theta)\) and \(v=g^{-1}(y)\). The unique shift \(s\) is specified by \[
 0\le s<1,\quad\Phi(y,s)=v
 \qquad\text{or}\qquad
 -1<s<0,\quad\Phi(v,-s)=y .
\] Externally \(s=B(v)-B(y)\). Put \[
 z=X(n_0+\theta+s),\qquad G(\theta,w)=A(g(z))-n_0.
\] The argument of \(X\) lies in \([n_0-1,n_0+2]\). Thus compact analytic restrictions of \(X,A\) and a compact restriction of \(g\) suffice, and \(G\) is bounded. At \(w=w_k\) we have \(B(v)=B(z)+k\), hence \(E_p^{\circ k}(g(z))=g(v)=y\). Applying \(A\) proves (5). \(\square\)

\textbf{Proof of Theorem 1.1.} Encode \(j\ge0\) by \(w_j\) and \(j<0\) by \(-w_{-j}\), writing \([j]_{\mathrm{c}}\) for the code. Every integer relation on these codes is definable by splitting signs and using predicates on powers of \(\Omega\). Represent \(j+\theta\) by \(([j]_{\mathrm{c}},\theta)\) for \(0\le\theta<1\). This bijection is external. Its code domain is definable. Order is lexicographic, addition uses a single carry, and the named integer predicates require zero fractional parts. For \(j=n_0+k\) use the coded shift from \(j\) to \(k\) and (5). The output is represented by \(([j+m]_{\mathrm{c}},G(\theta,w_k)-m)\) where \(m\) ranges over a fixed finite set by boundedness and the fractional part lies in \([0,1)\). The initial graph is parametrized by \((B(x),A(x))\) for \(c<x<X(n_0)\). It is bounded and definable by compact restrictions and the endpoint condition. Any bounded definable graph is coded by finitely many integer slices and fixed translations. This covers the restricted analytic symbols as well, handling zero extensions separately. Quantifiers range over the entire code domain, so every definable family pulls back to one definable family in \(\mathcal S^\sharp\).

For such a unary family \(D_a\) let \(D_{a,j}=\{\theta\in[0,1):j+\theta\in D_a\}\). Parameters and integer code vary in one family. Therefore \((\partial D_{a,j})^{(r)}=\varnothing\) for a single \(r\) independent of \(a,j\). On each open interval \((j,j+1)\) the boundary \(K=\partial D_a\) agrees with \(j+\partial D_{a,j}\), and derived sets agree there by locality. Hence \(K^{(r)}\subseteq\mathbb Z\) and \(K^{(r+1)}=\varnothing\). The sets \(D_a\cap(K^{(i)}\mathbin{\backslash} K^{(i+1)})\) for \(0\le i\le r\) are discrete and together with the interior cover \(D_a\). If multiplication were definable, ratios of integers would define \(\mathbb Q\cap(0,1)\) whose boundary survives every derivative. \(\square\)

\textbf{Corollary 4.2.} Theorem 1.1 still holds for a smooth \(A\) with the same Abel equation, positivity and endpoint hypotheses if all its compact restrictions, including the initial endpoint, are definable in \(\mathcal S\).

\emph{Proof.} Neither \S{}2 nor \S{}3 uses \(A\). In \S{}4 it occurs only on the two compact ranges in the profile and the initial graph. The same argument applies. \(\square\)

The next result excludes the eventual invariance used in the multiplication criterion discussed in \cite[\S{}1]{G9}, now even with all integer predicates.

\textbf{Corollary 4.3.} Put \(R(t)=B(X(t)+|\delta|)\) on a tail. No \(\mathcal M^\natural\)-definable set \(D\) with both \(D\) and its complement unbounded above satisfies \(t\in D\iff R(t)\in D\) eventually.

\emph{Proof.} Its boundary is unbounded by connectedness of rays and countable by the finite decomposition into discrete layers in the preceding proof. The tail homeomorphism \(R\) carries late boundary points to boundary points. Starting at one such point yields \(t_j=B(x+j|\delta|)\to\infty\) with gaps tending to zero since \(B'\to0\). For any \(0<u<v<1\), crossing each sufficiently late integer translate of \(u\) strictly for the first time lands before the translate of \(v\). Thus the fractional parts of the boundary are dense in \((0,1)\). They are definable using the integers and are countable. Their boundary is therefore \([0,1]\), which survives every derivative, contradicting Theorem 1.1. \(\square\)

\section{Changing the regularity of the coordinates}\label{changing-the-regularity-of-the-coordinates}

\textbf{Proposition 5.1 (removing drift).} For every admissible pair the limiting drift exists. Put \(\alpha=\mathrm{id}+P\) and \[
 \mathcal R_0=(\mathbb R,<,+,\alpha^{-1}\circ H,P|_{[0,1]}).
\] Then \(\mathcal R_0\) is o-minimal and remains so after adjoining all compact restrictions from \(\mathcal C\). Moreover \(\mathcal M\) and \((\mathcal R_0,\mathbb Z)\) are interdefinable. The structure \(\mathcal R_0\) has a pole, and \(\mathcal M\) is not locally o-minimal.

\emph{Proof.} On a tail \(\beta=A\circ g\circ X\) commutes with unit translation by conjugacy. Also \(\beta-H\to0\) by (1c) and the bound on \(A'\) obtained from Fact 2.A(1) with \(p,A\) in place of \(q,B\). Thus the limit in \S{}1 exists and \(\beta=\alpha\) on a tail, extending uniquely by unit translation to an increasing smooth diffeomorphism. Its restrictions to bounded intervals are definable in \(\mathcal S\) by compact restrictions in the formula for \(\beta\) and finitely many translations. The same holds for the inverse. The o-minimal Pfaffian closure of \(\mathcal S\) \cite{Sp} defines \(B\) on a tail by integrating \(1/\partial_u^+\Phi(x,0)\) and fixing the constant. Indeed the graph on an open tail is a maximal connected leaf of \(dy-B'(x)\,dx=0\) with first integral \(y-B(x)\). Rolle\textquotesingle s theorem along paths gives the Rolle property. On this tail we have \[
 \alpha^{-1}\circ H=B\circ g^{-1}\circ X.
\] For the remaining graph use \((B(x),\alpha^{-1}(A(x)))\) on a bounded initial interval as in \S{}4. This proves both o-minimality assertions.

For the reverse recovery we use only the periodic limit assertion of \cite[Theorem 6.6, Pairs of Abel functions on half-lines]{T}. Both coordinates satisfy its hypotheses on \(I\), and \(p\ne q\) makes \(P\) nonconstant. Alternatively, nonconstancy follows from \cite[Theorem 8.3]{CKP}. If \(P\) were constant, then \(A(x)-B(x)=H(B(x))-B(x)\) would tend to that constant, forcing \(p=q\). Here is the argument of \cite[Proposition 1.2]{G} in our language. The set \[
 \Pi=\{r\in\mathbb R:\lim_{t\to\infty}(H(t+r)-H(t)-r)=0\}
\] is definable using order, addition and the graph of \(H\). Since \(H(t)-t-P(t)\to0\), every period belongs to \(\Pi\). Conversely, taking \(t=s+n\) for fixed \(s\) and integers \(n\to\infty\) gives \(P(s+r)=P(s)\) for \(r\in\Pi\). This sequence is used only to prove the equality of sets. The period group is closed by continuity, contains \(1\), and is proper by nonconstancy. Thus \(\Pi=(1/m)\mathbb Z\) for some fixed positive integer \(m\). The image under \(m\)-fold addition is \(\mathbb Z\), with no field operations required.

The limit in \S{}1 is then definable by the usual quantified limit condition along integers, so \(\mathcal M\) defines \(P,\alpha\) and \(\alpha^{-1}\circ H\). Conversely \((\mathcal R_0,\mathbb Z)\) extends the restricted drift periodically by taking fractional parts, hence defines \(H=\alpha\circ(\alpha^{-1}\circ H)\). This also excludes ordinary multiplication in \(\mathcal R_0\) by Theorem 1.1.

On a tail the \(\mathcal R_0\)-definable function \[
 \eta(t)=\alpha^{-1}(H(t))-t=B(g^{-1}(X(t)))-t
\] is nonzero by \(\kappa(x)\sim\delta e^{-x}\) and tends to zero by boundedness of \(B'\). O-minimality makes it strictly monotone on a smaller tail. Its inverse there is a pole, a definable bijection from a bounded interval onto an unbounded one, as in \cite[\S{}3.1]{Wa}. For all sufficiently large integers \(n\) we have \(H(n)-n=\alpha(\eta(n))\). These values form a definable strictly monotone sequence converging to \(P(0)\). Its range is countable and infinite in every neighborhood of that limit, precluding local o-minimality. \(\square\)

\textbf{Proposition 5.2 (flat drift).} Given \(p\ne q\) and an analytic \(B\) as above, there exists on a sufficiently late common ray a smooth Abel coordinate \(A\) for \(E_p\) with positive derivative and nonconstant drift such that \((\mathbb R,<,+,A\circ X)\) defines multiplication.

\emph{Proof.} Let \(\eta(t)=B(g^{-1}(X(t)))-t\). This is definable on a tail in the o-minimal Pfaffian closure just used, independently of \(A\). By (1b)--(1c) and boundedness of \(B'\) it is eventually nonzero and tends to zero. It is therefore eventually strictly monotone.

Write \(g^{-1}(x)=x+\bar\kappa(x)\). The identity \(\bar\kappa=-\kappa\circ g^{-1}\) gives \(\bar\kappa=O(e^{-x/4})\) and \((g^{-1})'=1/(1+\kappa'\circ g^{-1})\). In each higher derivative the highest inverse derivative has coefficient \(1+\kappa'\circ g^{-1}\) after moving terms to the left. All other terms contain a positive derivative of \(\kappa\) and bounded lower inverse derivatives by induction. Thus every derivative of \(\bar\kappa\) has the same exponential bound. In \[
 B(g^{-1}(x))-B(x)=\bar\kappa(x)\int_0^1 B'(x+s\bar\kappa(x))\,ds
\] all derivatives of the integral are bounded by Fact 2.A(1). The same fact gives \(1/B'=O(x^2)\), with derivatives of at most polynomial growth by the quotient rule. Repeated application of \((1/B')d/dx\) gives \(\eta^{(m)}(t)=O_m(e^{-X(t)/5})\). Since \(B(x)=O(\log x)\) this is smaller than every inverse power of \(t\).

Consequently \(f(\theta)=\eta(1/\theta)\) extends smoothly and flatly by zero at \(0\) by the chain rule. Choose a smooth cutoff \(\psi\) equal to one for arguments at most 1 and zero from 2 onward. For an integer \(N\ge3\) sufficiently large that \(f\) is defined on \([0,2/N]\), set \(P(\theta)=\psi(N\theta)f(\theta)\), put it zero on \([2/N,1]\) and extend periodically. Increasing \(N\) if necessary gives \(\|P'\|_\infty\le1/2\) since \(|f|+|f'|=O(N^{-2})\) on the first interval. The drift is nonconstant. Set \[
 \alpha=\mathrm{id}+P,\qquad A=\alpha\circ B\circ g^{-1}.
\] The derivative is positive and \(A\circ E_p=A+1\) by conjugacy and periodicity. Restrict to a late open ray with its endpoint inside the original smooth domain. Then \(H(t)=\alpha(t+\eta(t))\) has limiting drift \(P\) by boundedness of \(\alpha'\).

The period-group argument in the proof of Proposition 5.1 applies verbatim, as in \cite[Proposition 1.2]{G}. It uses only the convergence \(H(t)-t-P(t)\to0\) and the continuity, unit periodicity and nonconstancy of \(P\). Thus the transition defines the time integers. The integer limit of its displacement therefore defines \(P\), hence also \(\alpha\) and \(\eta=\alpha^{-1}\circ H-\mathrm{id}\) on a tail. Fix an integer \(n_1\ge N\) with \(\eta\) strictly monotone on \([n_1,\infty)\). For each integer \(n\ge n_1\), the unique solution of \(P(\theta)=\eta(n)\) on \((0,1/n_1]\) is \(1/n\). The interval endpoint is a fixed real parameter. This defines a strictly decreasing positive null sequence with consecutive ratio tending to one. The null-sequence criterion \cite[Theorem 2.1]{G} for \(C^2\) pairs with nonconstant drift gives multiplication. \(\square\)

\textbf{Remark 5.3 (dependence on the null-sequence criterion and limits of the coding).} The appeal to \cite[Theorem 2.1]{G} in Proposition 5.2 uses the Miller conjecture result of Hieronymi and Walsberg \cite{HW} through that criterion. The proof of Theorem 1.1 uses neither the criterion nor \cite{HW}.

If \(\mathcal S\) defined the compact restrictions of this \(A\), the identity \(A(g(X(n+\theta)))=n+\theta+P(\theta)\) for one fixed large integer \(n\) would define \(P\) on the unit interval. The bounded signed shift from \(x\) to \(g^{-1}(x)\) is definable in \(\mathcal S\) as in Lemma 4.1 and equals \(\eta(B(x))\). Inverting the initial branch of \(P\) on \((0,1/n_1]\) would recover \(1/B(x)\) and then \(B(x)\). But \(B^{-1}(2B(x))\) dominates every fixed iterate of \(E\), contradicting Theorem 3.1. Thus the compact evaluation required in (5) is exactly where the example escapes Corollary 4.2. The construction establishes an existence statement for smooth coordinates, not a classification of all smooth drifts.

\textbf{Corollary 5.4 (joint definability with one smooth coordinate).} Let \(p\ne q\) be real and let \(B\) be a real analytic Abel coordinate for \(E_q\) with positive derivative on an invariant right ray. On a sufficiently late ray there exists a \(C^\infty\) Abel coordinate \(\widetilde A\) for \(E_p\) with positive derivative such that \(B\) and \(\widetilde A\) are jointly definable in an o-minimal expansion of the real field. No restriction of \(\widetilde A\) to a tail is real analytic.

\emph{Proof.} Take the conjugacy \(g\) from \S{}2. Its construction uses only \(p,q\). In Theorem 3.1, \(B\) supplies the bounded shifts \(\Phi\). Together with \(g\), the restricted functions and the exponential, these shifts generate \(\mathcal S\). No analytic coordinate for \(E_p\) is needed. The Pfaffian closure of \(\mathcal S\) defines \(B\) on a tail by the Rolle-leaf argument of Proposition 5.1. It also defines \(g^{-1}\) there. Put \(\widetilde A=B\circ g^{-1}\). Both factors are smooth with positive derivative on sufficiently late rays. Equation (1a) gives \[
 \widetilde A(E_p(x))=B(E_q(g^{-1}(x)))=\widetilde A(x)+1.
\] Since \(g^{-1}(x)-x\to0\) and \(B'\) is bounded, \(\widetilde A(x)-B(x)\to0\). Analyticity on any tail would force \(p=q\) by \cite[Theorem 8.3]{CKP}. \(\square\)

For an admissible pair, \(\alpha=A\circ g\circ X\) on a tail by Proposition 5.1, so \(\widetilde A=\alpha^{-1}\circ A\) there. The transition \(\widetilde A\circ X\) has zero limiting drift. Thus the joint definability obstruction in \cite[Corollary 8.4]{CKP} fails if even one coordinate is allowed to be merely smooth. Proposition 5.2 shows how changing this same coordinate by a periodic displacement can instead give multiplication. For comparison, \cite[Corollary 5.5]{G10} rules out a common o-minimal expansion even for the two bounded shift families of analytic coordinates with distinct parameters. Here \(\widetilde A\) is smooth but is not real analytic on any tail.

\textbf{Remark 5.5 (growth in the Pfaffian closure).} Proposition 5.1 uses only o-minimality of the closure. By Theorem 3.1 the base \(\mathcal S\) is exponentially bounded. Its Pfaffian closure defines \(B\) and \(X\), hence also \(x\mapsto X(2B(x))\). For every fixed \(j\) this eventually exceeds \(X(B(x)+j)=E^{\circ j}(x)\). Since \(E^{\circ2}>\exp\) eventually, this function exceeds every fixed exponential iterate. Thus the unrestricted preservation assertion in \cite[item (8), p. 9]{Ed} conflicts with this conclusion. See \cite[\S{}5.2]{G10} for the distinction between this assertion and results with additional hypotheses.

One can also check the hypothesis of Miller and Speissegger \cite[Corollary 2, p. 440]{MS}, as discussed in \cite[\S{}1.1]{CKP}. As in \cite[\S{}5.2, proof of Corollary 5.2]{G10}, we test asymptotic integration on \(B'\). The final step here uses exponential boundedness of the structure \(\mathcal S\) directly. The base \(\mathcal S\) defines \(B'\) by Theorem 3.1 and its proof. If an \(\mathcal S\)-definable \(f\) satisfied \(f'\sim B'\) on a tail, then \(f\) would be eventually strictly increasing and \(f\sim B\), by integrating upper and lower bounds for \(f'\) and using \(B(x)\to\infty\). For every fixed \(j\ge1\) we would have \[
 \frac{f(E_q^{\circ j}(x))}{f(x)}\longrightarrow1,
\] since \(B(E_q^{\circ j}(x))=B(x)+j\). Hence \(f^{-1}(2f(x))\) would eventually exceed every fixed iterate of \(E_q\), contradicting Theorem 3.1. This proves failure of asymptotic integration in \(\mathcal S\) itself. The preceding direct construction exhibits the resulting growth in its Pfaffian closure.

\section*{AI assistance}
ChatGPT 6.3 Astra (including work in Codex) and Claude Opus 5.6 developed the initial interpolation and orbit strategy. ChatGPT 6.3 Astra (including work in Codex) wrote and revised the manuscript, derived the finite analytic factorization and the signed shift formula, checked the rank and joint definability arguments and the correction to the valuation reference, and expanded the proofs concerning approximation, period groups and growth. It also clarified the comparison in Remark 5.5, checked citations against the published version of \cite{G10}, revised the references and prepared the TeX and PDF.

Claude Opus 5.6 proposed the conjugacy-jet construction, the d-minimality and invariant-set arguments, the smooth examples, the interdefinability and local o-minimality questions, and the joint definability observation in Corollary 5.4. Claude Opus 5.6 and Gemini 3.1 Pro reviewed successive drafts and checked the formatting. Claude Opus 5.6 also checked the references to \cite{G10} and reviewed the proof of Corollary 5.4, which it had proposed. These reviews and checks were performed by AI.

\begin{thebibliography}{99}
\bibitem{BS} A. Berarducci and T. Servi, \href{https://doi.org/10.1016/j.apal.2003.08.001}{An effective version of Wilkie\textquotesingle s theorem of the complement and some effective o-minimality results}, Ann. Pure Appl. Logic 125 (2004), 43--74. Numbering follows the manuscript dated 11 August 2003.
\bibitem{CKP} A. Chernikov, E. Kaplan and A. Padgett, \href{https://arxiv.org/abs/2612.33644v1}{A transexponential o-minimal structure}, arXiv:2612.33644v1 (2026).
\bibitem{Ed} M. J. Edmundo, \href{https://arxiv.org/pdf/math/0012051\#page=9}{An introduction to o-minimal structures}, arXiv:math/0012051v2 (2000).
\bibitem{EHM} C. Ealy, D. Haskell and J. Ma\v{r}\'{i}kov\'{a}, \href{https://arxiv.org/abs/1702.06504v2}{Residue field domination in real closed valued fields}, arXiv:1702.06504v2. Published in \href{https://doi.org/10.1215/00294527-2019-0015}{Notre Dame J. Formal Logic 60 (2019), no. 3, 333--351}.
\bibitem{FM} H. Friedman and C. Miller, \href{https://doi.org/10.2178/jsl/1120224720}{Expansions of o-minimal structures by fast sequences}, J. Symbolic Logic 70 (2005), 410--418.
\bibitem{FS} H. Friedman and C. Miller, \href{https://doi.org/10.4064/fm167-1-4}{Expansions of o-minimal structures by sparse sets}, Fund. Math. 167 (2001), 55--64.
\bibitem{G} E. Kato, \href{https://hexagonmath.org/2612.10405}{Scales of exponential Abel transitions: Uniform recovery of the unit and criteria for multiplication}, Hexagon 2612.10405 (2026).
\bibitem{G3} E. Kato, \href{https://hexagonmath.org/2612.10843}{Interpreting the real exponential field and recovering parameters from Abel transitions}, Hexagon 2612.10843 (2026).
\bibitem{G8} E. Kato, \href{https://hexagonmath.org/2612.13434}{Quasianalytic phases and uniform level bounds for translates of Abel transitions}, Hexagon 2612.13434 (2026).
\bibitem{G9} E. Kato, \href{https://hexagonmath.org/2612.13465}{Sparse interpolation of Abel transitions and the o-minimal two-group question}, Hexagon 2612.13465 (2026).
\bibitem{G10} E. Kato, \href{https://hexagonmath.org/2701.00083}{Finite Abel shifts and the o-minimal two-group question}, Hexagon 2701.00083 (2027).
\bibitem{HW} P. Hieronymi and E. Walsberg, \href{https://arxiv.org/abs/2612.28259v1}{A proof of Miller\textquotesingle s conjecture}, arXiv:2612.28259v1 (2026).
\bibitem{Ka} E. Kaplan, \href{https://elliotakaplan.github.io/Derivations_on_o-minimal_fields.pdf\#page=60}{Derivations on o-minimal fields}, Ph.D. thesis, University of Illinois Urbana-Champaign (2021).
\bibitem{KTTT} T. Kawakami, K. Takeuchi, H. Tanaka and A. Tsuboi, \href{https://doi.org/10.2969/jmsj/06430783}{Locally o-minimal structures}, J. Math. Soc. Japan 64 (2012), 783--797.
\bibitem{MS} C. Miller and P. Speissegger, \href{https://doi.org/10.2178/jsl/1190150053}{Pfaffian differential equations over exponential o-minimal structures}, J. Symbolic Logic 67 (2002), 438--448.
\bibitem{MT} C. Miller and J. Tyne, \href{https://doi.org/10.1305/ndjfl/1143468314}{Expansions of o-minimal structures by iteration sequences}, Notre Dame J. Formal Logic 47 (2006), 93--99.
\bibitem{RSW} J.-P. Rolin, P. Speissegger and A. J. Wilkie, \href{https://doi.org/10.1090/S0894-0347-03-00427-2}{Quasianalytic Denjoy--Carleman classes and o-minimality}, J. Amer. Math. Soc. 16 (2003), 751--777.
\bibitem{Sp} P. Speissegger, \href{https://doi.org/10.1515/crll.1999.508.189}{The Pfaffian closure of an o-minimal structure}, J. Reine Angew. Math. 508 (1999), 189--211.
\bibitem{T} E. Kato, \href{https://hexagonmath.org/2612.08229}{Change of base in tetration defines the integers}, Hexagon 2612.08229 (2026).
\bibitem{vdD} L. van den Dries, \href{https://doi.org/10.2307/2275729}{T-convexity and tame extensions II}, J. Symbolic Logic 62 (1997), 14--34.
\bibitem{vdD-c} L. van den Dries, \href{https://doi.org/10.2307/2586669}{Correction to "T-convexity and tame extensions II"}, J. Symbolic Logic 63 (1998), 1597.
\bibitem{Wa} E. Walsberg, \href{https://arxiv.org/abs/2002.10508v1}{Generalizing a theorem of B\`{e}s and Choffrut}, arXiv:2002.10508v1 (2020).
\end{thebibliography}
\end{document}